\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The face numbers of the state polytope of a chain code}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Question}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}

\newcommand{\NN}{\mathbb N}
\newcommand{\RR}{\mathbb R}
\newcommand{\init}{\operatorname{in}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\file}[1]{\texttt{#1}}

\title[The state polytope of a chain code]{The face numbers of the state polytope of a chain code}
\author{Dylan Ireland}
\date{December 2026}
\subjclass[2020]{52B20, 13P10, 52B05, 92B20}
\keywords{state polytope, toric ideal, Gr\"obner fan, combinatorial neural code, cyclohedron, Delannoy path}

\begin{document}

\begin{abstract}
A chain of $l+1$ circles, in which only consecutive circles cross, gives a combinatorial neural code and a toric ideal.
R.~Davis conjectured that the face numbers of the state polytope of this ideal count Delannoy paths by the number of their
diagonal steps. These are the face numbers of the $l$-dimensional cyclohedron, which has $l(l+1)$ facets. We show that the
conjecture is true for $l\le3$ and false for every $l\ge4$, that is, for five or more circles: the state polytope has at
least $l(l+1)+\lfloor(l-2)^2/4\rfloor$ facets. The proof is short. There are $l(l+1)$ facets whose normal vectors are the
roots of type $A_l$, and fibers that belong to an odd number of circles give more facets. For $l\le6$ we compute all face
numbers. For $l=4$ they are $(90,182,117,25,1)$, while the conjecture says $(70,140,90,20,1)$. We do not know all normal
vectors for general $l$.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The code and its ideal}

Let $l\ge1$. Draw circles $1,2,\dots,l+1$ in the plane such that two of them cross if and only if their numbers differ by
$1$, no point lies inside three of them, and none lies inside another one. Then draw a large circle around all of them, see
Figure~\ref{fig:circles}. A region inside the large circle is described by the set of the other circles that contain it.
These sets are
\[
  \varnothing,\qquad\{i\}\ \ (1\le i\le l+1),\qquad\{i,i+1\}\ \ (1\le i\le l).
\]
Written as vectors of zeros and ones, such sets are called codewords, and all codewords of a picture form a
\emph{combinatorial neural code}. The name comes from neurons that are active while an animal is in a certain area, one
circle for each neuron. The code of our picture is the code $P(l,0,\dots,0)$ of Davis \cite[Section~5]{Davis}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05]
  \draw (4.5,0) ellipse (4.7 and 1.75);
  \foreach \i in {1,...,5} \draw (1.5*\i,0) circle (1);
  \foreach \i in {1,...,5} \node at (1.5*\i,0) {$t_\i$};
  \foreach \i in {1,...,4} \node at (1.5*\i+0.75,0) {\small$s_\i$};
  \node at (5.25,1.25) {$t_0$};
\end{tikzpicture}
\caption{The chain of five circles ($l=4$) inside a large circle. The region with the label $t_i$, $i\ge1$, lies in circle
$i$ only, the region with the label $s_i$ in the circles $i$ and $i+1$, and $t_0$ belongs to the region outside the chain.}
\label{fig:circles}
\end{figure}

We take a variable for each of these $2l+2$ regions, as in the figure, and consider the homomorphism of polynomial rings
over a field that is given by
\[
  t_0\mapsto x_0,\qquad t_i\mapsto x_0x_i,\qquad s_i\mapsto x_0x_ix_{i+1}.
\]
Its kernel $I_l$ is the toric ideal of the code. (The region outside the large circle is left out in the definition of the
ideal, see \cite[Section~3]{Davis}. The factor $x_0$ belongs to the large circle and makes the ideal homogeneous.) The
ideal is spanned by the differences of any two monomials with the same image. We call the image of a monomial its
\emph{degree} and the set of all monomials of the same degree a \emph{fiber}. For example, $t_kt_{k+1}$ and $s_kt_0$ have
the degree $x_0^2x_kx_{k+1}$, so $t_kt_{k+1}-s_kt_0$ is in $I_l$.

\subsection{State polytopes}

For $w\in\RR^{2l+2}$ the \emph{initial form} $\init_w(f)$ of a polynomial $f$ is the sum of its terms of the largest weight,
where $w$ gives the weights of the variables. The initial forms of all $f\in I_l$ generate the initial ideal
$\init_w(I_l)$. A \emph{state polytope} of $I_l$ is a polytope $S\subset\RR^{2l+2}$ such that two vectors $w$ and $w'$ take
their minimum over $S$ on the same face if and only if $\init_w(I_l)=\init_{w'}(I_l)$. (Often the maximum is used. This
replaces $S$ by $-S$ and does not change what follows.) Such polytopes exist \cite[Theorem~2.5]{Sturmfels}, and the vertices
of $S$ belong to the different initial ideals of $I_l$ with respect to term orders. By definition all state polytopes of
$I_l$ have the same normal fan, the Gr\"obner fan of $I_l$. So they have the same number $f_k$ of faces of dimension $k$, for
every $k$.

\begin{example}\label{ex:three}
Let $l=2$. The ideal $I_2$ contains the binomials $t_1t_2-s_1t_0$, $t_2t_3-s_2t_0$ and $s_1t_3-t_1s_2$, and these three form a
Gr\"obner basis for every term order. There are six initial ideals, and the state polytope is a hexagon, see
Figure~\ref{fig:hexagon}. Its face numbers are $(f_0,f_1,f_2)=(6,6,1)$.
\end{example}

Davis found universal Gr\"obner bases and state polytopes for two other families of codes. The state polytopes are
permutohedra in one case and stellohedra in the other one \cite[Section~4]{Davis}. For the code of a chain Davis made a
conjecture, based on data computed with Macaulay2. It is the last statement of the preprint.

\begin{conjecture}[Davis {\cite[Conjecture 5.2]{Davis}}]\label{conj:davis}
Let $\ell=(l,0,\dots,0)\in\NN^n$ for some $l$. The state polytope of $P(\ell)$ has face numbers
\[
  f_k=\binom{n-1}k\binom{2(n-1)}{n-1}.
\]
Combinatorially, $f_k$ is the number of Delannoy paths from $(0,0)$ to $(n-1,n-1)$ with $k$ diagonal steps.
\end{conjecture}

A Delannoy path has steps $(1,0)$, $(0,1)$ and $(1,1)$. A path from $(0,0)$ to $(N,N)$ with $k$ diagonal steps has $N-k$ steps
of each of the two other kinds, so there are
\begin{equation}\label{eq:delannoy}
  \frac{(2N-k)!}{k!\,(N-k)!\,(N-k)!}=\binom Nk\binom{2N-k}N
\end{equation}
of them. With $N=n-1$ this is not the formula in the conjecture, except for $k=0$. For $n\ge2$ the printed formula cannot be
meant, whatever $n$ stands for: it gives $\binom{2(n-1)}{n-1}>1$ for the largest index $k=n-1$, while a polytope has only
one face of its own dimension. So we read the conjecture as its last sentence. The numbers \eqref{eq:delannoy} are positive
exactly for $0\le k\le N$, and for $k=N$ the number is $1$. Hence $n-1$ has to be the dimension of the state polytope. We
shall see that this dimension is $l$. So $n=l+1$ is the number of circles in the chain, and the conjecture says
\begin{equation}\label{eq:conj}
  f_k=\binom lk\binom{2l-k}l\qquad(0\le k\le l).
\end{equation}
(The zeros in $\ell$ play no role. If one reads them as single circles that cross no other circle, each of them adds one
codeword and one coordinate, but no relation.) These are the face numbers of the $l$-dimensional cyclohedron, which is
also called the associahedron of type $B$, see \cite{EHR}. In particular, \eqref{eq:conj} contains
\begin{equation}\label{eq:facets}
  f_{l-1}=l(l+1)
\end{equation}
for the number of facets.

\subsection{The result}

\begin{theorem}\label{thm:main}
Let $l\ge1$. The state polytopes of $I_l$ have dimension $l$ and at least
\[
  l(l+1)+\Bigl\lfloor\frac{(l-2)^2}4\Bigr\rfloor
\]
facets. For $l\ge4$ this is more than $l(l+1)$. So Conjecture~\ref{conj:davis} is false for every $l\ge4$. For $l=1,2,3$ it is
true in the form \eqref{eq:conj}.
\end{theorem}

The smallest counterexample is the chain of five circles in Figure~\ref{fig:circles}. Section~\ref{sec:proof} contains the
proof of the bound. It needs only fibers with two monomials of degree two and one more family of fibers, for $l=4$ a single
one with three monomials. The cases $l\le3$ are finite computations. The face numbers for $l\le6$ are in
Table~\ref{tab:faces} in Section~\ref{sec:table}. In Section~\ref{sec:question} we ask which vectors are normal to the facets.

\section{The polytope in the coordinates of the pairs}\label{sec:polytope}

For a degree $b$ let $F_b\subset\RR^{2l+2}$ be the finite set of the exponent vectors of the monomials of degree $b$, and let
$P_b=\conv F_b$. A degree is called a \emph{Gr\"obner degree} if some reduced Gr\"obner basis of $I_l$ contains a binomial of
this degree. The Minkowski sum of the polytopes $P_b$ for all Gr\"obner degrees is a state polytope of $I_l$
\cite[Theorem~7.15]{Sturmfels}. We may add other fibers:

\begin{lemma}\label{lem:add}
Let $B$ be a finite set of degrees that contains all Gr\"obner degrees. Then $\sum_{b\in B}P_b$ is a state polytope of $I_l$.
\end{lemma}

\begin{proof}
Two vectors $w,w'$ take their minimum over a Minkowski sum on the same face if and only if this is true for every summand. So
it is enough to show that for every degree $b$ the ideal $\init_w(I_l)$ determines the face of $P_b$ on which $w$ is minimal.
The elements of $I_l$ of degree $b$ are the combinations of the monomials of degree $b$ whose coefficients have the sum $0$. Let
$m$ be the least weight of a monomial of degree $b$. A monomial with a weight larger than $m$ is the initial form of its
difference with a monomial of weight $m$, so it lies in $\init_w(I_l)$. If $f\in I_l$ has degree $b$ and $\init_w(f)$ has the
weight $m$, then all terms of $f$ have the weight $m$, and $\init_w(f)=f$ has coefficients with the sum $0$. The elements of
$\init_w(I_l)$ of degree $b$ and weight $m$ are sums of such initial forms, so none of them is a monomial. Hence the monomials
of degree $b$ that are not in $\init_w(I_l)$ are exactly those of the smallest weight, and they determine the face.
\end{proof}

The $l+2$ vectors that belong to $t_0,t_1,\dots,t_{l+1}$, that is, the exponent vectors of $x_0,x_0x_1,\dots,x_0x_{l+1}$, are
linearly independent. So two different monomials of the same degree cannot agree in the exponents of all $s_1,\dots,s_l$, and a
vector in the linear span of the differences $F_b-F_b$ is determined by its coordinates at $s_1,\dots,s_l$. Hence the projection
\[
  \RR^{2l+2}\to\RR^l,\qquad\text{exponent vector}\ \mapsto\ \text{exponents of }s_1,\dots,s_l,
\]
maps every state polytope as in Lemma~\ref{lem:add} to an affinely isomorphic polytope. From now on we write every monomial as
the vector of its exponents of $s_1,\dots,s_l$, and $F_b$, $P_b$ and $S=\sum_{b\in B}P_b$ are subsets of $\RR^l$. Let
$d_1,\dots,d_l$ be the unit vectors in $\RR^l$.

For $c\in\RR^l$, $c\ne0$, let $S_c$ be the face of $S$ on which the scalar product with $c$ is smallest. It is the sum of the
corresponding faces of the $P_b$. So the linear space that is parallel to $S_c$ is spanned by all differences $v-v'$, where $v$ and
$v'$ are in the same fiber $F_b$ and both minimize the scalar product with $c$ in $F_b$. We call these differences the
\emph{directions} of $c$. If $S$ has dimension $l$, then $S_c$ is a facet if and only if $c$ has $l-1$ linearly independent
directions, and then $c$ is determined by the facet up to a positive factor.

\section{Proof of the bound}\label{sec:proof}

We use the following fibers.
\begin{enumerate}
\item[(a)] For $1\le k\le l$ the degree $x_0^2x_kx_{k+1}$. Two codewords with the sum $\{k,k+1\}$ are $\{k\},\{k+1\}$ or
$\{k,k+1\},\varnothing$. So the monomials are $t_kt_{k+1}$ and $s_kt_0$, and the fiber is $\{0,d_k\}$.
\item[(b)] For $1\le k\le l-1$ the degree $x_0^2x_kx_{k+1}x_{k+2}$. The monomials are $s_kt_{k+2}$ and $t_ks_{k+1}$, and the
fiber is $\{d_k,d_{k+1}\}$.
\item[(c)] For $1\le i<j\le l$ with $j-i=2r-1$ odd and $r\ge2$ the degree $x_0^{r+1}x_ix_{i+1}\cdots x_{j+1}$. Here $2r+1$
circles have to be divided among $r+1$ codewords, each with at most two circles. So there are $r$ pairs and one single circle,
and on each side of the single circle there is an even number of circles. Hence it is one of the circles
$i,i+2,\dots,i+2r=j+1$, and the fiber consists of the $r+1$ vectors
\begin{equation}\label{eq:vq}
  v_q=\sum_{p=0}^{q-1}d_{i+2p}+\sum_{p=q}^{r-1}d_{i+2p+1}\qquad(0\le q\le r),
\end{equation}
where $v_q$ belongs to the single circle $i+2q$.
\end{enumerate}
For $l=4$ the only fiber of the last kind has $i=1$, $j=4$, $r=2$. Its monomials are
\[
  t_1s_2s_4,\qquad s_1t_3s_4,\qquad s_1s_3t_5,
\]
and as vectors they are $d_2+d_4$, $d_1+d_4$ and $d_1+d_3$.

Let $B$ consist of all Gr\"obner degrees and all degrees in (a), (b) and (c). By Lemma~\ref{lem:add} the polytope
$S=\sum_{b\in B}P_b$ is a state polytope of $I_l$. By (a) it has the segments from $0$ to $d_k$ as summands, so its dimension is
$l$.

\medskip
\emph{Intervals.} Let $1\le i\le j\le l$ and $c=\pm(d_i+d_{i+1}+\dots+d_j)$. If $k$ is not in the interval $[i,j]$, then $c$ has
the value $0$ on both points of the fiber (a), so $d_k$ is a direction of $c$. If $i\le k<j$, then $c$ has the same value on both
points of the fiber (b), so $d_k-d_{k+1}$ is a direction of $c$. These are
\[
  \bigl(l-(j-i+1)\bigr)+(j-i)=l-1
\]
linearly independent vectors. So $S_c$ is a facet. There are $l(l+1)/2$ intervals and two signs, and we get $l(l+1)$ facets.

\medskip
\emph{Two ends.} Let $i,j,r$ be as in (c), and let $c=d_i+d_j$. If $k\ne i,j$, then $d_k$ is a direction of $c$ by (a). Now
consider the fiber (c). The coordinate of $v_q$ at $d_i$ is $1$ if $q\ge1$ and $0$ if $q=0$. Its coordinate at $d_j=d_{i+2r-1}$ is
$1$ if $q\le r-1$ and $0$ if $q=r$. So the scalar product of $c$ and $v_q$ is $1$ for $q=0$ and for $q=r$, and it is $2$ for all
other $q$. Therefore
\[
  v_r-v_0=(d_i-d_{i+1})+(d_{i+2}-d_{i+3})+\dots+(d_{j-1}-d_j)
\]
is a direction of $c$. It has the coordinate $1$ at $d_i$ and $-1$ at $d_j$. So it is linearly independent of the $l-2$ vectors
$d_k$ with $k\ne i,j$, and $S_c$ is a facet.

\medskip
\emph{Counting.} None of the vectors above is a positive multiple of another one, because $d_i+d_j$ with $j-i\ge3$ is not a
multiple of an interval vector. So all these facets are different. The number of pairs $i<j$ with $j-i\in\{3,5,7,\dots\}$ is
$(l-3)+(l-5)+\cdots$, where the sum contains all positive numbers of this form. This is $(l-2)^2/4$ if $l$ is even and
$(l-1)(l-3)/4=((l-2)^2-1)/4$ if $l$ is odd, and in both cases it is $\lfloor(l-2)^2/4\rfloor$. For $l\ge4$ it is at least $1$. This
proves the bound in Theorem~\ref{thm:main} and, with \eqref{eq:facets}, that Conjecture~\ref{conj:davis} is false for
$l\ge4$. \qed

\medskip
For $l=4$ the additional vector is $c=d_1+d_4$. In terms of weights one can take $w(s_1)=w(s_4)=1$ and $w=0$ for all other
variables. Then the two monomials $t_1s_2s_4$ and $s_1s_3t_5$ have the same weight $1$, and $s_1t_3s_4$ has the weight $2$.

\section{Small cases}\label{sec:table}

The matrix of the exponents of $x_0,\dots,x_{l+1}$ is totally unimodular, because the ones in every row are consecutive in a
suitable order of the columns \cite[Section~5]{Davis}. So the universal Gr\"obner basis consists of the primitive
binomials of $I_l$ \cite[Proposition~8.11]{Sturmfels}, and all exponents in them are $0$ or $1$. (A binomial $u-v$ in $I_l$ is
primitive if there is no other binomial $u'-v'$ in $I_l$ such that $u'$ divides $u$ and $v'$ divides $v$.) For small $l$ it is
easy to list them. For $l=1$ there is only $t_1t_2-s_1t_0$, and $S$ is a segment. For $l=2$ there are the three binomials of
Example~\ref{ex:three}, and $S$ is the sum of the segments from $0$ to $d_1$, from $0$ to $d_2$ and from $d_1$ to $d_2$. This is the
hexagon in Figure~\ref{fig:hexagon}. For $l=3$ there are the five quadratic binomials of the fibers (a) and (b) and the two
binomials
\[
  s_1t_3t_4-t_1t_2s_3,\qquad s_1s_3t_0-t_1s_2t_4
\]
of degree $x_0^3x_1x_2x_3x_4$. The fiber of this degree is $\{d_1,d_2,d_3,d_1+d_3\}$. So $S$ is the sum of five segments and a
tetrahedron. With the programs described below one finds that it has $20$ vertices, $30$ edges and $12$ facets.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.55,>=stealth]
  \draw[thick] (1,0)--(2,0)--(2,1)--(1,2)--(0,2)--(0,1)--cycle;
  \foreach \x/\y in {1/0,2/0,2/1,1/2,0/2,0/1} \fill (\x,\y) circle (1.3pt);
  \draw[->] (1.5,0)--(1.5,0.35) node[left] {\small$d_2$};
  \draw[->] (2,0.5)--(1.65,0.5);
  \draw[->] (0,1.5)--(0.35,1.5) node[below] {\small$d_1$};
  \draw[->] (0.5,2)--(0.5,1.65);
  \draw[->] (0.5,0.5)--(0.77,0.77) node[right] {\small$d_1+d_2$};
  \draw[->] (1.5,1.5)--(1.23,1.23);
  \node[left] at (-0.05,1) {\small$s_1t_0,\ s_2t_0,\ s_1t_3$};
  \node[below] at (0.9,-0.05) {\small$s_1t_0,\ s_2t_0,\ t_1s_2$};
  \node[right] at (2.05,1) {\small$t_1t_2,\ t_2t_3,\ t_1s_2$};
\end{tikzpicture}
\caption{The state polytope for three circles ($l=2$) with inner normal vectors of its six edges; the three without a
label are the negatives of the others. At three of the vertices the generators of the initial ideal are given.}
\label{fig:hexagon}
\end{figure}

\begin{table}[ht]
\centering
\begin{tabular}{clrrrrrrr}
\toprule
$l$ & & $f_0$ & $f_1$ & $f_2$ & $f_3$ & $f_4$ & $f_5$ & $f_6$\\
\midrule
1 & both & 2 & 1\\
2 & both & 6 & 6 & 1\\
3 & both & 20 & 30 & 12 & 1\\
\midrule
4 & state polytope & 90 & 182 & 117 & 25 & 1\\
 & conjecture & 70 & 140 & 90 & 20 & 1\\
\midrule
5 & state polytope & 480 & 1226 & 1103 & 408 & 53 & 1\\
 & conjecture & 252 & 630 & 560 & 210 & 30 & 1\\
\midrule
6 & state polytope & 3572 & 11194 & 13204 & 7186 & 1753 & 149 & 1\\
 & conjecture & 924 & 2772 & 3150 & 1680 & 420 & 42 & 1\\
\bottomrule
\end{tabular}
\caption{The face numbers of the state polytope for a chain of $l+1$ circles and the numbers \eqref{eq:conj}.}
\label{tab:faces}
\end{table}

Table~\ref{tab:faces} shows all face numbers for $l\le6$. In particular, the ideal for five circles has $90$ initial ideals
and not $70$. Two programs in Python accompany this paper as ancillary files. They need no other packages, use whole numbers
and fractions only, and run for less than a minute each.

The program \file{verify.py} works with monomials. For $l\le5$, and with the argument $6$ also for $l=6$, it finds the primitive
binomials from the definition, lists all monomials of their degrees, and finds all facets and all faces of the Minkowski sum of
the fibers. For $l=5$ it gets $9$ quadratic, $11$ cubic and $3$ quartic binomials, as in \cite[Table~1]{Davis}. It also checks
the facets in Section~\ref{sec:proof} for all $l\le12$. The program \file{second\_check.py} shares no code with it. Since the
matrix is unimodular, the state polytope has the same normal fan as the secondary polytope of the $2l+2$ codewords
\cite[Proposition~8.15]{Sturmfels}. The maximal cones of this fan belong to the regular triangulations of the codewords, and the
program computes the fan from the Gale dual for $l\le6$. Both programs find the same facets and the same face numbers. The normal
vectors of the facets are in the file \file{face\_numbers.json}. The bound for general $l$ does not depend on these computations.

\section{Which vectors are normal to facets?}\label{sec:question}

For $l\le3$ the only normal vectors are those of the intervals. If we write $d_k=\varepsilon_k-\varepsilon_{k-1}$ with the unit
vectors $\varepsilon_0,\dots,\varepsilon_l$ of $\RR^{l+1}$, these are the $l(l+1)$ roots $\varepsilon_a-\varepsilon_b$ of type
$A_l$. This explains why the numbers \eqref{eq:conj} appear for $l\le3$. The state polytope is simple in these
cases, so its normal fan is a complete simplicial fan whose rays are the roots. Two rays $\varepsilon_a-\varepsilon_b$ and
$\varepsilon_b-\varepsilon_c$ cannot belong to the same cone. For $a=c$ they are opposite, and for $a\ne c$ their sum is another one
of the rays and would lie inside the cone that they span. So no number occurs both as an $a$ and as a $b$ in the rays
$\varepsilon_a-\varepsilon_b$ of one cone. Hence these rays lie on a common face of the convex hull of all roots, and the fan is a
triangulation of the boundary of this root polytope. All triangulations of the boundary without new vertices have unimodular
simplices and the same face numbers, and one of them is dual to the cyclohedron \cite{ABHPS,EHR}.

For $l\ge4$ there are other normal vectors. For $l=4$ they are
\[
  d_1+d_4,\qquad d_1+d_2+d_4,\qquad d_1+d_3+d_4,\qquad d_1-d_3,\qquad d_4-d_2,
\]
and the state polytope is no longer simple. For $l=1,\dots,6$ the state polytope has
\[
  2,\ 6,\ 12,\ 25,\ 53,\ 149
\]
facets. The bound of Theorem~\ref{thm:main} is $46$ for $l=6$, so most of the normal vectors are not of the two kinds in
Section~\ref{sec:proof}. For $l=5$ there is also a coordinate $2$, for example in the normal vector $d_1+d_3+2d_4+d_5$.

\begin{question}
Which vectors are normal to the facets of the state polytope of a chain of $l+1$ circles? How fast does the number of facets
grow with $l$, and how fast does the number of initial ideals grow?
\end{question}

Davis asked more generally for a description of the universal Gr\"obner basis, the state polytope and all initial ideals for
the codes $P(l_1,\dots,l_k)$ of several chains that do not meet \cite[Problem~5.1]{Davis}. This problem remains open as well.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.


\begin{thebibliography}{9}
\raggedright

\bibitem{ABHPS}
F. Ardila, M. Beck, S. Ho\c{s}ten, J. Pfeifle, and K. Seashore, Root polytopes and growth series of root lattices, \emph{SIAM
J. Discrete Math.} \textbf{25} (2011), 360-378. \href{https://arxiv.org/abs/0809.5123}{arXiv:0809.5123}.

\bibitem{Davis}
R. Davis, State polytopes related to two classes of combinatorial neural codes, \emph{Adv. in Appl. Math.} \textbf{142}
(2023), 102418. The numbers of statements are those of version 2 of the preprint, 27 August 2018,
\href{https://arxiv.org/abs/1808.06721v2}{arXiv:1808.06721v2}.

\bibitem{EHR}
R. Ehrenborg, G. Hetyei, and M. Readdy, Simion's type $B$ associahedron is a pulling triangulation of the Legendre polytope,
\emph{Discrete Comput. Geom.} \textbf{60} (2018), 98-114. \href{https://arxiv.org/abs/1607.06061}{arXiv:1607.06061}.

\bibitem{Sturmfels}
B. Sturmfels, \emph{Gr\"obner Bases and Convex Polytopes}, University Lecture Series 8, American Mathematical Society,
Providence, RI, 1996.

\end{thebibliography}
\end{document}